\documentclass[11pt,reqno]{amsart}
\ifdefined\XeTeXversion\else\ifdefined\pdfoutput\pdfoutput=1\fi\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}
\renewcommand{\arraystretch}{1.12}
\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]
\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}

\DeclareMathOperator{\SO}{SO}

\newcommand{\go}[2]{\hyperref[#1]{#2\,\ref*{#1}}}
\newcommand{\proofat}[1]{\hyperref[#1]{proof}}

\newcommand{\rp}{R_p}
\newcommand{\ee}{\mathrm e}
\newcommand{\OOO}{\operatorname{O}}
\title[Kochen--Specker colourings at every prime]{Kochen--Specker colourings and Boolean formulas\\ on integer spheres at every prime}
\author{Eren Ercan}\email{eren321@gmail.com}
\date{30 December 2026}
\subjclass[2020]{Primary 81P13, 11D09, 68Q17}
\hypersetup{pdftitle={Kochen--Specker colourings and Boolean formulas on integer spheres at every prime}}
\begin{document}
\begin{abstract}
There are a finite graph $G$ and a positive integer $k$ such that for
every integer $n\ge2$ the graph $G$ is the full orthogonality graph
of distinct lines through integer vectors of length $n^k$ in ten
dimensions. No binary assignment selects one vertex from every
ten-clique of $G$. Ten is the least dimension that works for all $n$,
even if the graph and exponent may vary with $n$.

More generally, the satisfying assignments of any Boolean formula
are the restrictions of the basis assignments of a bounded-degree
graph of linear size, with the same number of extensions for every
solution. One graph per formula works at every prime. Even for
a fixed prime and polynomially bounded radius, the decision problem
is NP-complete with a constant gap, and counting is
$\#\mathrm P$-complete under metric reductions.

There are colourable systems of $O(N)$ lines in which at most one
of $N$ specified outcomes can be selected, each is attainable, and
their probabilities sum to $N/10$ in every quantum state. For every
multiple of $40$ from $120$ on, these probabilities also determine
the entire real density matrix. Other
systems have classical polytopes of exponential semidefinite
extension complexity.

In dimensions eight and nine we prove a converse for odd prime powers.
A binary assignment on the sphere of radius $p^{Cm}$ satisfying the
basis rule restricts at radius $p^m$ to a colouring of the entire
unit sphere over $\Z[1/p]$, for one absolute integer $C$. All $240$ and
$270$ possible restrictions occur, respectively, once $m$ exceeds
an absolute constant, ignoring isolated lines. The proof bounds
denominators in integral orthogonal changes of coordinates by
solving quadratic equations on affine spaces of dimension at least five.
\end{abstract}
\maketitle
\section{A single finite test}\label{sec:first}
A measurement in an orthonormal basis has one outcome.
Can one select that outcome in every basis, making the same
decision whenever a line occurs again? The Kochen--Specker
theorem gives a finite obstruction over the reals. We ask how
much arithmetic freedom the same finite test can have.

For an integer $D\ge1$ let $T_d(D)$ consist of the lines through
integer vectors of length $D$ in $\R^d$. Equivalently they have
unit representatives with denominators dividing $D$. If $D\mid E$
then $T_d(D)\subset T_d(E)$. A \emph{basis assignment} takes values
in $\{0,1\}$ with sum one in every orthogonal basis of lines in the
set. A proper colouring gives different colours to perpendicular
lines. A realization of a graph by lines is \emph{faithful} if the
lines are distinct and two of them are perpendicular precisely when
the vertices are adjacent.
\begin{maintheorem}\label{main:G}
There is a finite graph $G$ with no basis assignment on its
ten-cliques and an integer $k\ge1$ such that $G$ has a faithful
realization in $T_{10}(n^k)$ for every $n\ge2$. For odd $n$ and
$d\le9$ the union of all $T_d(n^j)$ has a proper $d$-colouring.
\end{maintheorem}
Thus every unital subring of $\Q$ properly containing $\Z$ realizes
the same obstruction by unit vectors. A reduced fraction of denominator
$n>1$ gives $1/n$ by B\'ezout. For example, the tests using only
powers of two and only powers of three have identical incidences,
although their common unit vectors are coordinate vectors.

\newpage
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \u/\v/\c/\col in {0/1.05/1/PaleOchre,1.15/3.65/4/PaleBlue,3.75/6.25/4/PaleTeal,6.35/7.4/1/PaleOchre}{
\fill[\col,rounded corners=2pt] (\u,0) rectangle (\v,2.8);
\node[text=Ink] at ({(\u+\v)/2},3.08) {$\c$};}
\foreach \j/\s/\a/\b/\c/\d in {1/x/a/X/0/0,2/y/b/0/Y/0,3/z/1/0/0/0,4/w/0/U/V/h}{
 \node at (-.35,3.08-.69*\j) {$\s$};
 \foreach \xx/\t in {.525/\a,2.4/\b,5/\c,6.87/\d}{
 \node at (\xx,3.08-.69*\j) {$\t$};}}
\draw[Ink!45](-.58,1.35)--(7.4,1.35);
\draw[Blue,thick,->](2.68,2.3) .. controls (3.18,2.1) and (3.18,.7) .. (2.68,.4);
\draw[Teal,thick,->](5.26,1.61) .. controls (5.77,1.4) and (5.77,.7) .. (5.26,.4);
\node[below,text=Blue] at (2.4,-.06){$X\cdot U=a$};
\node[below,text=Teal] at (5,-.06){$Y\cdot V=b$};
\draw[Ink!40](7.8,-.50)--(7.8,3.32);
\node[text=Ink,font=\bfseries\small] at (10.34,3.04){If $x$ and $y$ are selected};
\foreach \i in {0,...,9}{
\ifnum\i=0
\draw[very thick,Rust] (8.31,1.94)--(8.31,.55);
\foreach \a/\t in {1.94/z,.55/w}
\node[circle,fill=Rust,text=white,inner sep=2pt] at (8.31,\a){$\t$};
\else
\foreach \a in {1.94,.55}{
\pgfmathsetmacro{\xx}{8.47+.386*\i}
\ifnum\i<5\def\cc{Teal}\else\def\cc{Blue}\fi
\draw[\cc,thick] (\xx-.087,\a-.087)--(\xx+.087,\a+.087)
(\xx-.087,\a+.087)--(\xx+.087,\a-.087);}
\fi}
\node[font=\footnotesize] at (10.43,2.39){Coordinate basis};
\node[font=\footnotesize] at (10.43,.99){Reflected basis};
\node[text=Rust] at (10.1,-.18){$z\perp w$};
\node[text=Ink] at (5.75,-1.05)
{$\displaystyle x\cdot y=ab,\qquad
R=I-(z-w)(z-w)^{\mathsf t},\qquad Rx=x,\quad Ry=y,\quad Rz=w.$};
\end{tikzpicture}
\caption{Two forced choices. The zeros of $x,y$ exclude nine
coordinate lines between them. The two scalar equations let a
reflection fix both inputs and move the only remaining choice to
a perpendicular line. The same nine exclusions now hold in the
second basis. Every cross in the picture can be enforced by a
complete basis.}\label{fig:force}
\end{figure}
\tableofcontents
\medskip
\noindent{\large\bfseries Results and proofs}\par\smallskip
{\small\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.04}\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}Xp{.166\linewidth}@{}}
\toprule
\textbf{Input}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
Every integer $n\ge2$ & One faithful graph, radius $n^k$, sharp dimension ten &\hyperref[proof:G]{Theorem A}\\
Odd prime powers, $d=8,9$ & The restrictions from radius $p^{Cm}$ are precisely the global ones &\hyperref[proof:B]{Theorem B}\\
Boolean formulas & Linear size, bounded degree and equal numbers of extensions &\hyperref[proof:logic]{Theorem C}\\
Fixed prime, polynomial radius & NP-completeness with a gap and counting hardness &\go{cor:hard}{Corollary}\\
All quantum states & Sharp ratio $N/10$ on $N$ attainable outcomes &\hyperref[proof:prob]{Theorem D}\\
Classical optimization & Exponential bounds at every fixed approximation factor &\go{thm:extension}{Theorem}\\
Varying affine sections & Polynomial height with real and congruence conditions &\go{lem:quad}{Lemma}\\
\bottomrule
\end{tabularx}}
\newpage
Write $\rp=\Z[1/p]$ for a prime $p$ and identify its unit-vector
lines with $\bigcup_j T_d(p^j)$. When $p$ is odd, reduce the entries
of a unit vector modulo two and call its set of odd positions its
\emph{support}. This convention concerns parity throughout. An
all-odd line is perpendicular to no unit vector, since a unit vector
has an odd number of odd entries. We may prescribe values on such
lines independently.
\begin{maintheorem}\label{main:B}
There are absolute integers $C,m_0$ with the following property.
For $d=8,9$, any odd prime $p$ and $m\ge1$, every basis assignment
on $T_d(p^{Cm})$ agrees on $T_d(p^m)$ with one on the entire unit
sphere over $\rp$. Off the all-odd lines, the latter are precisely
the indicators of families of $8$ supports for $d=8$
and $15$ supports for $d=9$, of sizes $1$ or $5$, with pairwise
odd intersections. For $m\ge m_0$ the restrictions distinguish all
$240$ and $270$ families, respectively.
\end{maintheorem}
We shall use only the basis rule, even for the extension assertion.
A perpendicular pair in a finite set need not be
part of any of its bases.

\subsection*{Arithmetic context}
Cortez, Morales and Reyes \cite[Question 2 and pp.~16--17]{CMR}
ask which prime supports on squared lengths allow a Kochen--Specker
colouring of rational directions. Their two closing questions ask
for infinitely many incomparable obstructed supports in a fixed
dimension and for an obstruction in some dimension for each
nonempty support. Theorem~\ref{main:G} gives both with one graph.
A direction of permitted squared length can fail to have a rational
unit representative. We work with unit representatives and bound
the exponents in their denominators.

We can also prescribe the choices on marked lines. A Boolean
formula here has clauses of at most three literals, with size
$s\ge1$ counting variables and clauses. Allowing arbitrary Boolean
formulas in the usual connectives gives the same result by introducing
one variable per gate, uniquely determined by its inputs.
\begin{maintheorem}\label{main:logic}
For every such formula $\varphi$ there is a graph on $O(s)$
vertices of bounded degree with one marked vertex per variable.
Every edge lies in a ten-clique. Restriction of the basis
assignments to the marks has image precisely the satisfying
assignments of $\varphi$. Each has the same positive number
$M_\varphi$ of preimages, with $M_\varphi$ computable in
polynomial time.

The graph is independent of the prime. For every prime $p$ it
has a faithful realization on an integer sphere in dimension ten
of radius a power of $p$ at most $(2ps)^{C_0}$ for an absolute
constant $C_0$. The coordinates can be constructed in time
polynomial in $p$ and $s$.
\end{maintheorem}

\begin{maintheorem}\label{main:prob}
For each multiple $N$ of $40$ with $N\ge120$ there is a colourable
system on $O(N)$ lines of bounded degree in dimension ten with $N$
pairwise nonorthogonal marked lines. Every basis assignment selects
at most one mark, and each mark is selected by some assignment.
In every quantum state the sum of the marked probabilities is
$N/10$, the largest possible state-independent ratio to the
classical maximum. The marked projections span all real symmetric matrices. The graph and marks are common to faithful
realizations at every prime with the bounds of Theorem~\ref{main:logic}.
\end{maintheorem}

The pair exclusion in Figure~\ref{fig:force} is a $01$-gadget in
the terminology of Ramanathan et al.\ \cite{RR}. Their Theorem 5
proves NP-completeness for graphs avoiding specified forbidden
subgraphs. Our instances come with integer coordinates. Every
basis of the resulting lines is tested. We place the exclusion
around many prescribed pairs, keeping the graph unchanged and
bounding all denominators at once. The threshold in Theorem~\ref{main:G}
and the unrestricted assignment counts in Theorem~\ref{main:B}
appear in \cite{Prior}. Here the exponent and graph are uniform,
and the larger finite sphere already forces the restrictions. The main quantitative input
is a form of the circle method for sums of squares under linear
constraints. Sardari \cite[Theorem 1.2]{Sar} gives a sharp
approximation exponent in rank at least five for a fixed form.
Here even the perpendicular lattices change with the prime.
We prove the polynomial bound we need, without optimizing its exponent.

\section{Points of controlled height on a sphere}\label{sec:height}
Put $Q(v)=v\cdot v$. The height of a rational number is the larger
of the absolute numerator and the positive denominator in lowest
terms. Use the maximum height for a list. Throughout the proof
the dimensions are bounded. A polynomial bound in $H\ge2$ means
$H^{O(1)}$, with the exponent independent of the prime. For
vectors over $\rp$ of bounded real length and $H=p^m$ this amounts
to a denominator dividing $p^{Cm}$ for a constant $C$.
We can compose any fixed number of such bounds.

\begin{lemma}\label{lem:quad}
Let $H\ge p$. On a rational affine subspace of dimension $s\ge5$,
specified by linear equations, consider $Q(x)=b$ with positive
radius in the subspace. Suppose the equations and $b$ have height
at most $H$. Impose integrality at every prime $\ell\ne p$, with
a specified congruence modulo an integer $M\le H$ prime to $p$.
Assume solutions exist locally with these conditions. Given any
real solution, there is a solution over $\rp$ satisfying the
congruence, within $1/H$ of the given one, of height polynomial
in $H$.
\end{lemma}
\begin{proof}
Use free coordinates and subtract the perpendicular projection $x_0$
of zero onto the subspace. Write $x=x_0+Tz$ with $T$ having an
identity submatrix. All entries have polynomial height by minors.
Choose integers $D,E$ of polynomial size so that $Dx_0$ is integral,
$B=ET^{\mathsf t}T$ is integral positive definite and
$N=ED^2(b-Q(x_0))$ is a positive integer. We seek
\[
 z=\frac{w}{DP},\qquad F(w)=w^{\mathsf t}Bw=NP^2,\qquad P=p^L .
\]
It suffices to take $w$ in one coset $c+A\Z^s$, where $A$ is
of polynomial size and prime to $p$. Indeed at $\ell\ne p$ a local
solution gives integral $w$ by the free coordinates. Match these
vectors modulo the prime-to-$p$ part of the product of $DM$
and a common denominator for $T$. This preserves integrality
and all the congruences. Use the Chinese remainder theorem
and take $0\le c_i<A$.

Put a smooth nonnegative bump $W$ on $w/P$ about the indicated
point of $F=N$, equal to one on a ball of half its radius. We can
take radius $H^{-O(1)}$ small enough for the required error.
All fixed derivatives and the support are polynomially bounded.
The singular integral
\[
 \mathcal J=\int_{F=N} W\,\frac{dS}{|\nabla F|}
\]
is at least $H^{-O(1)}$. Indeed the eigenvalues of $B$ and their
reciprocals are polynomially bounded, so the change to a round
sphere has polynomial distortion and the radius $\sqrt N$ lies
between one and a polynomial in $H$.

We give the weighted count in the coset, with
$\ee(t)=\exp(2\pi i t)$ and $G(v)=F(c+Av)$,
\begin{equation}\label{eq:count}
 \frac{P^{s-2}}{A^s}\,\mathcal J\prod_\ell \sigma_\ell
       + O(H^{O(1)}P^{s/2}),\qquad
 \sigma_\ell=\lim_{j\to\infty}\ell^{-j(s-1)}
 \#\{v\bmod\ell^j:G(v)\equiv NP^2\bmod\ell^j\}.
\end{equation}
For verification, integrate the exponential sum for $G(v)-NP^2$
over a period. On the Farey arc of order $P$ about a reduced
$a/q$, put $\beta=P^2(\alpha-a/q)$. Both half lengths in this
coordinate lie between $P/(2q)$ and $P/q$ by the mediant
dissection. Poisson summation on residue classes modulo $q$ gives
the factor $P^{s-2}/(Aq)^s$ and, for each $j\in\Z^s$, the factors
\[
 \sum_{v\bmod q}\ee\left(\frac{a(G(v)-NP^2)+j\cdot v}{q}\right),
 \qquad I\left(\beta,\frac{Pj}{Aq}\right)
 =\int W(x)\ee\left(\beta(F(x)-N)-\frac{Pj\cdot x}{Aq}\right)\,dx ,
\]
up to a phase from $c$ equal to one for $j=0$.
The complete sum is at most $q^{s/2}|\det(2A^2B)|^{1/2}$ in
absolute value. Squaring and differencing leaves only shifts in
the kernel of $2A^2B$ modulo $q$, whose size is bounded by the
determinant by Smith form.

Uniformly in the linear frequency $\xi$ we have
$|I(\beta,\xi)|\le H^{O(1)}(1+|\beta|)^{-s/2}$. For $|\beta|\ge1$
this follows by Fourier inversion of $W$ and evaluation of the
quadratic Gaussian integral, inserting a Gaussian cutoff and
letting it tend to one. The $L^1$ norm of $\widehat W$ is polynomially
bounded by integration by parts. For $|\xi|>H^{C_0}(1+|\beta|)$
with $C_0$ sufficiently large, repeated integration by parts in
the direction $\xi$ gives $H^{O_J(1)}|\xi|^{-J}$ for each fixed $J$.
Consequently the sum of absolute values of the integrals over
$j\ne0$ at fixed $\beta$ on the arc is bounded by
\[
 H^{O_J(1)}(1+|\beta|)^{-s/2}
        \left(\frac{q(1+|\beta|)}P\right)^J \quad(J>s).
\]
Indeed below the cutoff the number of nonzero lattice frequencies
is bounded by a constant times the $J$th power of
$H^{C_0}Aq(1+|\beta|)/P$. Above it one can use $J+s$ integrations.
Integrating gives $H^{O(1)}(q/P)^{s/2-1}$, also the bound for
the two missing tails of the zero frequency. Summing with the
complete sum bound over $a,q$ gives the error in \eqref{eq:count}.

The full zero-frequency integral is $\mathcal J$ by Fourier
inversion and the coarea formula. The series of normalized complete
sums at zero frequency is multiplicative, and its term at $q$ is
at most $H^{O(1)}q^{1-s/2}$ in absolute value. Extending it past
$P$ costs the same error. Summing first over powers through
$\ell^j$ combines all additive characters modulo $\ell^j$, giving
the density in \eqref{eq:count} by orthogonality.

For primes away from $2A\det B$ the complete sum estimate with
trivial kernel gives $\sigma_\ell=1+O(\ell^{1-s/2})$. At
$\ell\ne p$ a local solution has a partial derivative of valuation
at most $v_\ell(2AN)$, by taking the dot product of $\nabla G$
with $c+Av$. A derivative of valuation $h$ gives a density at
least $\ell^{-(2h+1)(s-1)}$ by fixing the other entries modulo
$\ell^{2h+1}$ and applying Hensel's lemma.
At $p$ take a primitive integral isotropic vector of $F$ over
$\Q_p$, which exists by isotropy in rank at least five. Since
$p\nmid A$ it lies in the local coset. The adjugate matrix gives
a derivative of valuation at most $v_p(\det(2B))$. For
$P>|\det(2B)|^2$ this vector lifts to a solution at the target
$NP^2$ with the same derivative bound. These estimates at $p$,
at exceptional primes and at the bounded small primes give a
product at least $H^{-O(1)}$. The remaining factors have product
bounded below by a positive constant. Since $s-2>s/2$, taking
the first $p$-power beyond a sufficiently large fixed power of
$H$ gives a positive count and the desired height.
\end{proof}

\begin{remark}\label{rem:avoid}
We can avoid a bounded list of polynomial equalities of bounded
degree, each proper on the sphere, also inside a ball of radius
at least $H^{-O(1)}$ about a real point. To see the uniformity,
use orthonormal coordinates and stereographic projection from
the antipode on the rescaled round sphere. A parameter ball of
radius $H^{-O(1)}$ suffices, by the bounds on the radius from
the proof. On rescaling that ball to unit size, clear denominators
in the product polynomial. Normalize its maximum there to one.
Equivalence of norms in the fixed space of polynomials bounds
the gradient and gives a smaller ball of fixed positive radius
on which it is nonzero. Map back and apply the lemma with increased
$H$. This works also on a product of spheres. A nonzero polynomial
on a connected sphere cannot vanish on a nonempty open patch.
\end{remark}

\section{Matching vectors by reflections}\label{sec:move}
We use the reflection $S_v=I-2vv^{\mathsf t}/Q(v)$.
If $Q(v)=1$ or $2$, it has entries in $\rp$ whenever $v$ does.
Say that a list over $\rp$ is primitive if it is linearly independent
modulo every odd prime different from $p$. For odd $p$ let $J$ be
the vector of ones over $\F_2$. An orthogonal matrix fixes $J$
modulo two, since $J\cdot v=v\cdot v$ there.

\begin{lemma}\label{lem:match}
Let $7\le l\le10$, $H\ge p$, and $q=1-t^2$ for $t\in\rp$,
$|t|\le1/10$. For odd $p$ suppose $t\in4\Z_2$.
Two primitive vectors of squared length $q$ in $\rp^l$ of
height at most $H$ can be matched by an orthogonal matrix over
$\rp$ of polynomial height. For odd $p$ exclude vectors reducing
to $J$. A bounded number of reflections of squared length two
suffice.
\end{lemma}
\begin{proof}
We first describe one step between vectors $u,v$ of squared
length $q$. Require the pair to be primitive and
$|u\cdot v|\le q/2$. For odd $p$ require also that their reductions
be perpendicular and have sum different from $J$. Seek
\begin{equation}\label{eq:bridge}
       Q(z)=q,\qquad u\cdot z=v\cdot z=q-1 .
\end{equation}
Then $Q(u-z)=Q(v-z)=2$. The two reflections take $u$ to $z$
and $z$ to $v$. The least real squared norm subject to the two
equations is $2(q-1)^2/(q+u\cdot v)<q$.

At an odd prime other than $p$, solve both linear equations on
reduction. The common kernel has nonsingular rank at least $l-4$.
On such a nonsingular summand complete the square and use a
hyperbolic plane to solve at a smooth point, setting one isotropic
coordinate to one. The solution lifts. At two, when required, the
span is unimodular and its orthogonal complement is odd, since $J$
does not belong to the reduced span. Indeed its only possible
expression there is the sum of the two reductions.
An odd unimodular dyadic lattice of rank at least five represents
every odd unit. To see this, split off odd lines. If an even block
remains, combine an odd line with a unimodular even plane from that
block. The sum of the line generator and a basis vector of the
plane has odd norm and its complement is odd, as is seen by
pairing with the other basis vector. Thus the ternary sum
diagonalizes and we may repeat. In a diagonal basis use one or
three of four entries to get the desired residue modulo four,
using one entry if both residues occur. Twice another basis vector
can toggle the residue modulo eight. Solve for an odd coordinate
by the dyadic square criterion. The projection dictated by
\eqref{eq:bridge} has even coordinates in the span, so the remaining
target is odd. Lemma~\ref{lem:quad} applies in dimension $l-2$.

We next insert two intermediate vectors so that all three steps
satisfy these conditions. For odd $p$ the possible weights of a
reduction are $1,5,9$. In ten positions a weight nine can first be
changed to five by reflection with six odd positions meeting it in
five. A dyadic normal of norm two exists with this support. Six
ones and one two in a further position give ten,
which is two modulo eight. Adjust an odd entry by the square
criterion. At odd primes use two coordinate ones.
Lemma~\ref{lem:quad} gives the reflection with the stated reduction.
Now each input has at least two even positions.

Write the resulting inputs as $u,v$. Choose distinct indices $j,k$
with $u_j,v_k$ even for odd $p$. For $p=2$ take distinct indices so that $u$ has a nonzero entry
outside $j$ and $v$ one outside $k$.
We construct $b$ next to $u$ with parity $e_j$, then $c$ next to
both $b,v$ with parity $e_k$, omitting parity conditions for $p=2$.
In this order we can make $b$ have a nonzero entry outside $k$.
The sums of consecutive parities cannot be $J$ since the input
weights are now at most five.

Here is the construction for either new vector $w$ with designated
index $i$ and with one or two prescribed neighbours $r$. Impose
\[
                 w_i=p^{-5},\qquad L(w)=0,
\]
where $L$ avoids position $i$ and $L(r)\ne0$ for all the neighbours.
Use a single coordinate if possible. Otherwise use the sum of
one nonzero coordinate from each of the two disjoint supports
outside $i$, here referring to nonzero entries over $\Q$.
This choice leaves at least four unrestricted coordinates.
For odd $p$ the remaining norm $q-p^{-10}$ is divisible by eight
in $\Z_2$, so four even coordinates suffice by the four-square
theorem and compactness. At odd primes outside $p$ the free
coordinates contain a hyperbolic plane on reduction. Only primes
dividing some $L(r)$ can cause dependence. At each such prime,
proportionality to any $r$ forbids at most one vector because
$w_i$ is a unit. There are more than two smooth solutions, by
using the hyperbolic plane and varying two other coordinates.
Prescribe an allowed lift modulo each such prime. Their product
has polynomial size. Finally, the real sphere admits a point with
$|w\cdot r|<q/2$ for all neighbours. Take its free part orthogonal
to both, leaving only the contribution from position $i$.
Lemma~\ref{lem:quad} and Remark~\ref{rem:avoid} complete the
construction. Each of the three consecutive pairs now admits
\eqref{eq:bridge}.
\end{proof}

\begin{corollary}\label{cor:pair}
In dimensions $8,9,10$ two primitive pairs of unit vectors
over $\rp$ with the same inner product $t$ as in
Lemma~\ref{lem:match} are matched by an orthogonal matrix over
$\rp$ of polynomial height in the input heights and $p$.
For odd $p$ require that neither pair sum to $J$ modulo two.
In particular such an orthogonal pair extends to a basis with
this height bound.
\end{corollary}
\begin{proof}
Take the first vectors to the first axis using the lemma with
$t=0$. Neither can reduce to $J$ since its inner product with
a unit vector would be odd. The remaining coordinates of the
second vectors are primitive of squared length $1-t^2$. The
excluded sum is precisely the case of all odd remaining entries.
Apply the lemma again. For the last assertion an orthogonal pair
is automatically primitive.
\end{proof}

\section{Two perpendicular choices}\label{sec:two}
For a sufficiently small absolute $c_0>0$ write
$\delta=c_0p^{-2}$. In this section a bound on height is polynomial
in $p$ and the heights of the given points. All choices may be
made with this bound. We start with pairs that are primitive.
\begin{lemma}\label{lem:primitive}
Let $x,y$ be a primitive pair of unit vectors over $\rp$ in
dimension $8,9$ or $10$, with $0<|t|=|x\cdot y|<\delta$.
Require $p$ odd in dimensions eight and nine.
For odd $p$ suppose $t\in4\Z_2$ and $x+y\not\equiv J\bmod2$.
A bounded number of bases of polynomial height forbid simultaneous
selection. In dimension ten one may use the same graph for every
such pair and prime, retaining all nonedges.
\end{lemma}
\begin{proof}
For odd $p$ take $a=2/p^2$ and for $p=2$ take $a=1/4$.
Then $b=t/a\in\rp$ has absolute value at most $c_0$ and is even
at two when $p$ is odd. As in Figure~\ref{fig:force} take a model
\[
 x=(a,X,0,0),\qquad y=(b,0,Y,0),\qquad z=e_1,\qquad
 Q(X)=1-a^2,\quad Q(Y)=1-b^2 .
\]
In dimensions eight and nine take two ternary blocks and leave the
remaining one or two coordinates free. In ten use two blocks of
four and one free coordinate. We need the blocks primitive at
odd primes outside $p$.

For the ternary blocks when $p$ is odd, clear a squared power of
$p$. Each positive target is $1$ or $5\bmod 8$ and is represented
by the three-square theorem. The representations can be made
primitive. At every odd prime dividing all entries, a hyperbolic
plane gives a primitive local representation. By local Witt
extension take a lattice isometric to the standard one containing
the original vector primitively there. Keep the original lattice
elsewhere. Intersecting these lattices gives an integral unimodular
lattice, by the Chinese remainder theorem after bounding denominators.
It has an orthonormal basis by Minkowski's theorem in ranks three
and two. In this basis the vector gives the required representation,
with its size bounded by its length. We shall need the ternary
construction only for odd $p$.

In four coordinates require all entries to be nonzero. After
clearing denominators the target $N$ can be taken odd. For odd
$p$ we can increase it by any even power of $p$. For $p=2$ use
$(3,2,1,1)/4$ for $X$, and write $b=B/2^l$ in lowest terms.
The odd integer $2^{2l}-B^2$ is arbitrarily large uniformly by
taking $c_0$ small, since $0<|b|\le c_0$. Jacobi's four-square
formula and M\"obius inversion give
$8N\prod_{\ell\mid N}(1+1/\ell)$ primitive representations of
an odd $N$. Those with a zero entry number $O_\epsilon(N^{1/2+\epsilon})$
by summing the divisor bound for two squares over a third entry.
This proves the assertion with polynomial height. For odd $p$
each block has just one odd entry, by reduction modulo four.

The pair in the model is primitive and satisfies the parity
condition where required. Corollary~\ref{cor:pair} allows us to
work in these coordinates. The coordinate basis forces $z$ if
both inputs are selected. To force a perpendicular choice take
$w=(0,U,V,h)$ with
\begin{equation}\label{eq:two}
         X\cdot U=a,\qquad Y\cdot V=b,\qquad Q(w)=1.
\end{equation}
The real squared radius is $1-a^2/(1-a^2)-b^2/(1-b^2)>0$.
At odd primes away from $p$ the two equations on the last $d-1$
entries are independent on reduction. The common kernel has
nonsingular rank at least $d-5\ge3$, so the argument of
\eqref{eq:bridge} applies. At two for $p$ odd take
$U=aX/Q(X)$ and $V=bY/Q(Y)$, both even. If necessary add twice
a vector of odd norm in $X^\perp$ to $U$ to toggle the remaining
target modulo eight. Such a vector comes from projecting an axis
at an even entry of $X$. We can now take a single odd entry in
$h$ by the square criterion. Thus Lemma~\ref{lem:quad} gives $w$
with this parity when required. In ten dimensions require all nine
entries after the first to be nonzero by Remark~\ref{rem:avoid}.
Each varies on the sphere since neither block is on an axis.

Reflection in $z-w$ fixes $x,y$ and takes $z$ to $w$.
The reflected basis therefore forces $w$ as well. Complete the
pair $z,w$ and each required perpendicular pair between an input
and a basis member by Corollary~\ref{cor:pair}. For odd $p$ the
pairs in the coordinate basis use distinct singleton supports,
and reflection preserves the condition on their sum. The same
is true for $z,w$ by construction. This proves exclusion by bases.

In dimension ten, before these pair completions, the graph consists
of two disjoint bases with the single edge $z,w$ between them.
In each basis $x$ meets the five vertices perpendicular to it,
$y$ meets the other four and the last vertex in common with $x$,
where the nine positions after the first are ordered as in the
figure. Indeed in the lower block of the reflection the entries are
$\delta_{ij}-w_iw_j$ for $i,j>1$, all nonzero.
No three lines lie in a plane. Two coordinate axes cannot span a
column of the reflection or either input. The reflected statement
follows by symmetry. The plane of $x,y$ contains no axis, and a
linear combination of an axis and a reflected column with nonzero
coefficient on the latter has at most two zero coordinates.
The next paragraph justifies the faithful completions.
\end{proof}

\subsection*{Attaching many copies}\label{sec:free}
Here we work in dimension ten. Suppose a finite configuration
with no three coplanar lines already contains $x,y$ of the lemma.
To place the two new bases, rotate about the plane $P$ of $x,y$,
fixing it pointwise. Any other line on either side of the
attachment has a nonzero component in $P^\perp$. Its orbit spans
at least that eight-space. A mixed inner product can therefore be
made nonzero, by rotating the two nonzero perpendicular components
relative to each other. For three lines with two on one side, use
the orbit on the other side to avoid their plane, using inverse
rotations if necessary. Incidences with the shared endpoints are
already decided. Thus we can retain the stated graph and the
absence of coplanar triples.

The freedom just used is available with polynomial height. The
real special orthogonal group on $P^\perp$ is covered by products
of eight reflections, by successive alignment of axes and repetition
of pairs of equal reflections. Take normals of norm one. At an
odd prime other than $p$ the perpendicular equations are independent
on reduction with nonsingular kernel rank at least six, so a unit
normal exists by smooth lifting. At two, for odd $p$, the span
is unimodular with odd complement, as in \eqref{eq:bridge}.
Lemma~\ref{lem:quad} and Remark~\ref{rem:avoid} on the product of
the eight spheres allow all finitely many proper polynomial
conditions to be avoided. The height bound depends on the fixed
size of the construction.

For a pair completion use Corollary~\ref{cor:pair} and the very
same rotations about the perpendicular pair. No old third line
belongs to its plane. This adds eight new vertices, joined only
within their ten-clique. The preceding argument again retains the
condition on triples. We can therefore perform every pair completion
after all two-basis configurations have been placed.

\begin{lemma}\label{lem:link}
Let $x,y$ be unit vectors in dimension ten over $\rp$ with
$0<|x\cdot y|<\delta/4$, and for odd $p$ require
$x\cdot y\in4\Z_2$ and $x+y\not\equiv J\bmod2$.
One fixed graph with these two marked vertices can be attached
faithfully, in polynomial height, to any fixed finite system with
no three coplanar lines. It forbids precisely the choice $(1,1)$
on the marked vertices under the basis rule. The same exclusion
by a bounded number of bases holds for odd $p$ in dimensions
eight and nine.
\end{lemma}
\begin{proof}
Take $x$ to $e_1$ by Lemma~\ref{lem:match}, writing $t=x\cdot y$.
The orthogonal case, when needed separately, follows by
Corollary~\ref{cor:pair}. We will insert a basis $(h_i)$ so that
\[
       (e_1,h_i)\quad(i>1),\qquad (h_1,y)
\]
are all primitive pairs to which Lemma~\ref{lem:primitive} applies.
Choosing $x$ forces $h_1$, which excludes $y$.

Take $h_i=S_u e_i$ for $u=(c,v)$ with $Q(u)=1$.
Choose $c<1$ sufficiently close to one that $0<1-c^2<(\delta/100)^2$.
Impose $c\equiv1$ at every odd prime away from $p$ dividing
$1-t^2$ and, for odd $p$, modulo $2^{10}$. An arithmetic progression
of numerators over a sufficiently large power of $p$ does this with
polynomial height, since the product of the primes is polynomial
in the input heights. Put $A=1-2c^2$. Then $A\ne0,\pm t$.
At two if required take $v$ divisible by four using four squares.

At odd primes away from $p$, dependence of a unit pair means
equality up to sign. By symmetry of $S_u$, $h_i=\pm e_1$ implies
$h_1=\pm e_i$. Thus a bad reduction would give $A=0$ or $A=\pm t$.
At every such prime $c$ is nonzero on reduction by its construction,
so $h_1=(A,-2cv)$ excludes at most $2d$ possible $v$.
There are more smooth solutions than this on $Q(v)=1-c^2$,
by fixing one hyperbolic coordinate to one and choosing $d-3$
arbitrary entries before solving for its partner. Prescribe an
allowed solution at these primes. Their product is polynomially
bounded by the numerators of $A,A-t,A+t$. Apply Lemma~\ref{lem:quad}.
The pairs have the required small inner products, congruences
and parities since $S_u$ is near a sign change in the first position.

We may avoid every additional perpendicularity and coplanar triple
when inserting this basis. Indeed for each nonzero $r$ the vectors
$S_u r$ span the whole space as $v$ varies. If $s\cdot S_u r$
vanished identically, the quadratic term in $v$ would be scalar
on the sphere. Its symmetric matrix has rank at most two, so
one of the tails of $r,s$ vanishes. The linear term then forces
the other tail to vanish for nonzero $r,s$, contradicting $A\ne0$.
Use also $S_u^{-1}=S_u$ and Remark~\ref{rem:avoid}. This ensures
all inner products under test are nonzero. Attach the $d$ exclusions
of Lemma~\ref{lem:primitive} and complete their edges as above.

For clarity, in dimension ten the graph has no additional
ten-cliques. Before completion, each of the two new bases meets
the other by a single edge. An endpoint is adjacent to only five
vertices of each. Different attachments have no edges between
their new vertices. Each completion involving any fresh vertex
has just its own ten-clique. For one primitive exclusion, the
choices $00,01,10$ extend by choosing in each basis a position
after the first admissible for the chosen input, then completing
each remaining edge independently. In the inserted basis take
$h_1$ precisely when $x$ is chosen, otherwise take $h_2$.
This proves extendibility for each allowed input.
\end{proof}

\section{A graph independent of the denominator}\label{sec:graph}
First we construct a list of bases with shared lines. We shall
separate the occurrences of each line and then recover their
equal values using Lemma~\ref{lem:link}.

Let $A,B$ be the circulants with first rows $(1,1,-1,0,0)$ and
$(1,0,1,0,0)$. Their cyclic autocorrelations at shifts one and
two are $0,-1$ and $0,1$. Consequently
\[
 M=\begin{pmatrix} A&B\\-B^{\mathsf t}&A^{\mathsf t}\end{pmatrix},
                  \qquad M^{\mathsf t}M=5I_{10}.
\]
Let $P$ range over even permutations followed by even sign changes.
Each column of $PM$ is uniform on the
$\binom{10}5 2^4=4032$ signed lines of weight five, by transitivity
using zero positions to correct parity. A basis assignment would
therefore select $4032/10$ lines. Applying the similarity $M^{-1}$
to every column gives an obstructed list of orthonormal bases
\begin{equation}\label{eq:ten}
                        M^{-1}PM .
\end{equation}
One can retain at most $4032$ bases. The average incidence vector
in $\R^{4032}$ lies in the affine hyperplane of sum ten.
Carath\'eodory's theorem expresses the same vector as a convex
combination of at most $4032$ incidence vectors. Fix such a list.

\subsection*{The two simultaneous approximations}
We want the bases of \eqref{eq:ten} to move independently by
less than $\delta/20$ in real operator norm, retaining their entries
modulo four for odd $p$. We give the group calculation needed at
two, since a qualitative density assertion would leave the height
uncontrolled.

\begin{lemma}\label{lem:group}
For $8\le d\le10$, in the reduction of $\OOO_d(\Z_2)$ modulo four,
the reflections of squared lengths one and two generate a subgroup
of index at most two. It contains the reductions of \eqref{eq:ten}
when $d=10$.
\end{lemma}
\begin{proof}
The subgroup is normal by conjugation. Modulo two it contains
permutations and the operations $x\mapsto x+(x\cdot B)B$ for
every six-set $B$, by the dyadic normal in Lemma~\ref{lem:match}.
These reduce every orthogonal basis coming from $\Z_2$ to the
axes. Indeed its column weights are $1\bmod4$. A weight nine
in ten positions becomes five by using five of its entries
and one outside. A weight five becomes one in the same way.
A column cannot fill the remaining positions when there is another
column, since all have odd weight. In later steps the normal may
use an earlier position for its extra even coordinate.

An element of the kernel of reduction modulo two is $I+2E\bmod4$.
Orthogonality gives symmetry of $E$ modulo two. The norm of each
column modulo eight gives an even number of off-diagonal ones.
Multiplication adds the matrices $E$. Axis reflections give the
diagonals. A normal of norm one with any five odd entries exists
by taking five ones and an extra two, then adjusting an odd entry
since the squared length is nine. Its reflection adds the clique
on those five positions off the diagonal.

These cliques span all even-edge graphs with even degrees over
$\F_2$. Indeed two cliques differing in one vertex give a complete
bipartite graph on two and four vertices. For a fixed pair the
four-sets span the even subsets of the remaining positions by
exchanging one position. Thus every four-cycle occurs. Every
even-degree graph is a sum of triangles, by splitting cycles
along chords. Any two triangles sum to a sum of four-cycles,
by changing one vertex at a time. This proves the index bound.
Finally the even signed permutations used here are products of
commutators of signed permutations. Three-cycles are commutators
of transpositions, and a pair of sign changes is the commutator
of a sign change with the transposition exchanging the two
positions. Conjugating by $M$ takes signed permutations into
$\OOO_{10}(\Z_2)$, since five is a unit there. Their commutators
lie in the indicated subgroup.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:G}]\phantomsection\label{proof:G}
For odd $p$ choose a word in the reflections of
Lemma~\ref{lem:group} for each matrix \eqref{eq:ten} modulo four.
Its determinant fixes the parity of the word length. Pad with
pairs to length at least ten. Over the reals choose normals of
the same prescribed squared lengths whose ordered product of
reflections is the desired matrix. This is possible by the
reflection decomposition, padding by pairs. For $p=2$ use the real decomposition alone, again padded to
length at least ten.

Approximate each normal on its sphere by Lemma~\ref{lem:quad},
retaining its dyadic residue modulo four when $p$ is odd.
All integral local conditions hold since one and two are sums
of unit coordinate squares. Accuracy a fixed small multiple of
$\delta$ suffices since the word lengths are bounded. Thus heights
are polynomial in $p$, and independent perturbations of the bases
avoid all coincidences, all perpendicularities between different
bases and all coplanar triples by Remark~\ref{rem:avoid}.
Indeed the products cover the component of real orthogonal
matrices of the specified determinant, on which each forbidden
relation is proper. We use separate vertices for the occurrences
of the original lines.

Order the occurrences of each repeated line cyclically. From each
occurrence forbid joint choice with each of the other nine positions
in the next basis. These pairs have inner products of absolute value
less than $\delta/4$. For odd $p$ they are orthogonal modulo four,
and their reductions cannot sum to $J$ since in the original
basis there is a third perpendicular column of odd weight.
Use Lemma~\ref{lem:link} on every such pair. The resulting graph
is independent of $p$ and its realization is faithful. The number
of steps is bounded absolutely, so all denominators divide $p^k$
for one integer $k$ independent of $p$. Choosing an occurrence
forces the corresponding choice in the next basis, hence agreement
around the cycle. This contradicts the weighted average for
\eqref{eq:ten}. For arbitrary $n\ge2$ take a prime $p\mid n$ and
use $T_{10}(p^k)\subset T_{10}(n^k)$.

For sharpness, a unit vector with odd denominator in nine
positions has support size $1,5$ or $9$. Supports meeting oddly
cannot give perpendicular vectors. Label the positions cyclically
from zero to eight. Give position eight as a colour to its
singleton and to the five-sets whose complements are
\[
            0124,\quad0135,\quad0167,\quad0236,\quad0257,
                 \quad0347,\quad0456
\]
or the complements of these blocks in $\{0,\ldots,7\}$. Use
all cyclic translates of the rule. The seven displayed blocks
intersect pairwise in two positions, and the fourteen four-sets
meet evenly within one colour. Their translates give all $126$
four-sets once, as one verifies by listing the successive cyclic
gaps up to cyclic permutation. The full support may take any
colour. In fewer coordinates omitted singleton colours are
excluded by orthogonality. This proves the lower bound.
\end{proof}

\section{Extension from a larger sphere}\label{sec:last}
\begin{proof}[Proof of Theorem~\ref{main:B}]\phantomsection\label{proof:B}
Fix $d=8,9$ and $H=p^m$ with $p$ odd. Work away from the
all-odd lines. We can use bases of polynomial height whenever
their height bounds are uniform in $H$. They all lie on
$T_d(p^{Cm})$ once $C$ is sufficiently large. We first prove
that the assignment depends only on the ray modulo four.

Every unit vector of polynomial height under consideration can be
put in a basis by Lemma~\ref{lem:match}. A second such vector
congruent to it modulo four and within $\delta/8$ of it has the
same value. Indeed its inner products with the other basis vectors
are in $4\Z_2$ and are small at infinity. No two of their supports
sum to $J$ since they have a third perpendicular support in the
reduced basis. Use Lemma~\ref{lem:link}, or
Corollary~\ref{cor:pair} for a zero inner product. Thus selection
of the second forces the first and conversely.

Consider all unit vectors over $\Z_2$ modulo four, identifying
opposite signs. Each such residue can be represented arbitrarily
near any prescribed real unit vector, with error $\delta/100$ and
height polynomial in $p$, by Lemma~\ref{lem:quad}. Along a real
arc between two representatives of one residue, subdivide into
pieces of length at most $\delta/20$ and approximate the division
points in that same residue. The preceding comparisons give
equality for the two ends. The number of pieces can grow with $p$.
The height bound remains uniform because each comparison starts
with two independent approximations of controlled height.
This defines a binary value on every residue, including those
not yet present at radius $p^m$, except the isolated ones.
It agrees with the given assignment at radius $p^m$.
Two residues orthogonal modulo four cannot both be selected.
Indeed their supports cannot sum to $J$, by weight modulo four
in these two dimensions. Approximate perpendicular real vectors
and use the same exclusion.

Here and below there is no iteration of a height bound around
the set of residues. First choose representatives, and the finitely
many test bases specified below. All have heights at most $H^{C_1}$.
Take the auxiliary arc points independently within this bound,
increasing $C_1$ once. The completions and pair exclusions applied
to these points and to the original vectors have height at most
$H^{C_2}$ for a fixed $C_2$. Taking $C\ge C_2$ justifies all
the comparisons simultaneously.

\subsection*{Averaging on one reduced basis}
A support $A$ of size one or five has representatives modulo four
\begin{equation}\label{eq:sig}
 A+2u,\qquad u\in\F_2^d/\langle A\rangle,\qquad
              (J+A)\cdot u=(1-|A|)/4\pmod2 ,
\end{equation}
where $A$ in the first expression uses entries zero and one.
The condition is the norm modulo eight. Solving for an odd
coordinate by the square criterion gives every such lift with
the specified sign modulo four.

Call a list of $d$ mutually perpendicular supports of size one
or five a parity frame. Any such list lifts to an orthogonal
matrix over $\rp$ of polynomial height in $p$. Use the six-set
reflections and permutations of Lemma~\ref{lem:group}, approximating
each normal with its prescribed parity by Lemma~\ref{lem:quad}.
Moreover, any two perpendicular supports are in such a frame.
Reduce the first to an axis, then the second within the remaining
positions. A six-set operation preserves the weight modulo four
since it acts only at odd intersection. A weight nine in nine
positions cannot arise as it would be $J$, fixed by all operations.

Use one lifted frame as coordinates. For each axis $i$ the other
$d-1$ positions of $u$ in \eqref{eq:sig} are bits of even sum.
The mean fractions selected over the $d$ supports add to one.
Indeed in these coordinates act by reflections with normals of
norm one on five odd positions as in Lemma~\ref{lem:group}, again
lifting by Lemma~\ref{lem:quad}. On the residues of axis $i$
this adds any four-set among the other positions by using a
five-set containing $i$. The four-sets span the even vectors.
Average over the finite group of these operations modulo four,
choosing one word per element. Each column is uniform on its
own residues and each basis has sum one.

If $k$ of the supports have positive selected fraction, each must
fix $k-1$ bits. For distinct active labels $i,j$, the bit at $j$
on a selected representative of $i$ must differ from the bit at
$i$ on every selected representative of $j$, by orthogonality
modulo four otherwise. The sum of fractions is at most $k/2^{k-1}$
for $k<d$ and at most $d/2^{d-2}$ for $k=d$. Consequently one
support is full or two supports are half full, each cut out by
one bit.

A half over $A$ with companion $B$ fixes the functional $B\cdot u$
in the original coordinates, since changing coordinates translates
the bits and acts on differences by the reduced orthogonal matrix.
By \eqref{eq:sig} any other companion gives the same functional
on differences, so equals $B$ or $B+J+A$. The latter has even
weight in eight positions and weight $3\bmod4$ in nine.
But a unique companion cannot occur. In the lifted basis apply
a six-set operation to the companion and five other positions
avoiding the first axis. The resulting frame contains $A$ and
omits $B$. This excludes halves.

\subsection*{Which full supports occur?}
The $64$ or $135$ supports are transitive under six-set operations
and permutations. Averaging a parity frame gives respectively
$8$ or $15$ selected supports, necessarily meeting pairwise oddly.
Conversely a family of this size meeting pairwise oddly meets
each frame at most once, and the same average is one. Every
frame therefore meets it once, since one may average the orbit
of any given frame. Such families give the claimed extensions
on the full sphere and on every smaller sphere.

For reproducibility, order the supports as binary integers and
write $L$ for this list. To count the families use
\[
 N(L,0)=1,\qquad
 N(L,r)=\sum_{a\in L}
 N\bigl(\{b\in L:b>a,\ a\cdot b=1\bmod2\},r-1\bigr).
\]
Return zero immediately for $|L|<r$. This visits each family
once by its least element. The counts are
\[
\begin{array}{crrrr}
\toprule
 d&|L|&r&N(L,r)&\text{families through one fixed support}\\
\midrule
 8&64&8&240&30\\
 9&135&15&270&30\\
\bottomrule
\end{array}
\]
Every support occurs at a bounded power of $p$ by the frame
construction. Hence the restrictions distinguish the families
from that exponent on. This finishes the proof.
\end{proof}

\section{Encoding Boolean formulas by bases}\label{sec:boolean}

The finite graph of Theorem~\ref{main:G} has a further use.
Before attaching the exclusions, its bases can be treated as
independent ten-way choices. Removing just the right exclusion
leaves two positions which every assignment has to select.
We use these forced values to restrict a basis to an arbitrary
list of outcomes. To count assignments we will also have to
control the number of ways to fill the auxiliary bases.

\subsection*{Placing a growing number of bases}
We describe a finite system by a list of ordered real orthogonal
matrices, allowing repetitions. Each position in each matrix
is a separate variable. Each matrix asks for one of its positions
to be selected. Between positions in distinct matrices we may put
an exclusion, meaning that they cannot both be selected.
We use two kinds of matrices.
\begin{enumerate}
\item the identity, with exclusions between different coordinate
indices in different copies,
\item copies of the system in \eqref{eq:ten} with the exclusions
from its cyclic comparisons. Within a copy we may omit any of
the exclusions and multiply every matrix on the left by the
same signed permutation.
\end{enumerate}
If a matrix of the second kind is the identity before the common
left multiplication, we can also use its positions for exclusions
with matrices of the first kind whenever the underlying axes differ.
The same applies between two such distinguished matrices in distinct
copies. These rules concern only the positions of the real matrices
before approximation.

\begin{lemma}\label{lem:list}
With $s$ matrices and exclusions in total, the system has an
orthogonality graph of size $O(s)$ realizing precisely its allowed
choices on the listed positions by the basis rule. Its degree is
bounded for bounded incidence at each position. Every edge is in
a ten-clique. The graph is independent of $p$ and can be realized
faithfully by unit vectors over $\rp$ with common denominator a
power of $p$ at most $(2ps)^{C_1}$, for an absolute $C_1$.
The realization can be found in time polynomial in $p$ and $s$.
\end{lemma}
\begin{proof}
Replace every exclusion by the same ordered graph from
Lemma~\ref{lem:link}. Use the approximation of
Theorem~\ref{main:G}, including signed permutations, which are
products of reflections of squared lengths one and two.
All comparisons are orthogonal before approximation. For odd
$p$ their reductions cannot sum to $J$, either by the third
column argument or because they are distinct axes. After
approximation the original bases are disjoint, with no edges
between them. Each attachment extends each permitted pair of
values. No ten-clique crosses two different attachments, since
a fresh vertex has no neighbours outside its own attachment,
apart from the shared endpoints. The description in
Lemma~\ref{lem:link} also shows that every edge is covered.
In particular using all bases of the full graph gives precisely
the specified constraints on the original positions.

Here are details ensuring a polynomial bound when the number of
attachments grows. In Remark~\ref{rem:avoid} we can avoid $m$
proper polynomial conditions of bounded degree at a cost polynomial
in $m$ as well as in the height. Use a parameter box inscribed
in the prescribed patch of the product of spheres. In stereographic
coordinates the product after clearing denominators has degree
$O(m)$ in a bounded number of variables. On the box rescaled
to $[-1,1]^l$, normalize its maximum absolute value to one.
Markov's inequality for a polynomial on an interval, applied on
coordinate segments, bounds all partial derivatives by $O(m^2)$.
Moving slightly into the box from a maximum gives a subbox of
side $\gg (1+m)^{-2}$ where it is nonzero. Mapping back only
costs a polynomial factor. This estimate does not use the
heights of coefficients of the polynomials being avoided.

Place the original bases one at a time. A new column avoids
the planes of old pairs, and an old column avoids the planes of
new pairs, since the products of reflections cover the prescribed
component. The conditions on each new basis involve at most a
quadratic number of old pairs. Next place the inserted bases
of Lemma~\ref{lem:link}, then the two bases of each primitive
exclusion, then the completions. Within each step the only
arithmetic input from other steps is the already placed endpoints.
Other lines enter just the avoidance conditions. Consequently the
height bound is composed a fixed number of times, independently
of $s$. This gives the asserted common denominator.

For the algorithm one can enumerate the new vectors or matrices
at each placement over increasing powers of $p$, testing dot
products, ranks and congruences by integer arithmetic. For the
initial bases test closeness to the stated rational matrices,
and for each inserted basis test the small inner products and
primitivity required at the next step. Primitivity is tested by
the gcd of the minors after clearing denominators and removing
factors of two and $p$. Each remaining attachment of bounded
size can be found by enumerating its coordinates with its
prescribed graph and the avoidance conditions. The preceding
bounds apply for every earlier choice satisfying the tests.
The number of coordinates in one search is bounded absolutely,
so enumeration takes polynomial time in the numerical value of
$p$ and the system size. This is a complexity bound with large
constants.
\end{proof}

\subsection*{Forcing a value}
Fix an inclusion-minimal subset of the exclusions of the finite
system in the proof of Theorem~\ref{main:G} that makes it
inconsistent. Delete one member of this subset. The resulting
system is satisfiable and both endpoints of the deleted exclusion
are selected in every solution. Otherwise the solution would
satisfy the deleted constraint too.
We may take the original list in this argument to be the full
finite orbit in \eqref{eq:ten}. Left multiplication by the
inverse of the matrix of the first endpoint sends the list to
itself up to reordering, since the matrices form a group.
The endpoint now lies in the identity matrix. By a further signed
permutation we obtain a forced one at any requested axis, with
forced zeros at the other nine. We will use a fresh copy whenever
a forced value is needed. The graph of each copy, with its internal
exclusions replaced, has a fixed positive number $D$ of basis
assignments, independent of its orientation and of the prime.

\begin{proof}[Proof of Theorem~\ref{main:logic}]\phantomsection\label{proof:logic}
First describe a finite constraint system on copies of the
identity. To suppress an unused position, put an exclusion between
it and a forced one on a different axis.
Give each Boolean variable two positions, numbered one and two,
in its own basis. For each clause give the satisfying rows of
its truth table separate positions numbered from three on in
another basis. There are at most seven rows for three distinct
variables, and at most four for fewer. Exclude each row together
with each variable position inconsistent with it. All the
axis indices in such a comparison differ. Thus the variable
choices determine the clause choices uniquely if the formula is
satisfied, and have no extension otherwise.

For bounded degree in a formula with many occurrences, use one
variable basis per occurrence. Along the list of occurrences of
a variable insert a binary basis with positions three and four
between each consecutive pair. Require equality on both sides
of the insertion by excluding the two unequal pairs at each
comparison. The inserted choices are again unique. Keep one
basis for a variable with no occurrences. Mark the true position
of one basis for each variable. There are linearly many bases
and exclusions, with a bounded number per position. This already
proves the projection assertion by Lemma~\ref{lem:list}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \y/\name/\u in {2.05/F/1,.1/E/2}{
\node[left] at (-.42,\y) {$\name$};
\foreach \i in {0,...,9}{
\pgfmathsetmacro{\x}{.57*\i}
\pgfmathtruncatemacro{\dist}{abs(\i-\u)}
\ifnum\dist=0
\node[fill=Blue,circle,inner sep=2pt,text=white] at (\x,\y){\ifnum\u=1 $x$\else $y$\fi};
\else
\pgfmathsetmacro{\z}{\y+(\u==1?.75:-.75)}
\draw[Teal,thick](\x,\y)--(\x,\z);
\node[draw=Teal,fill=white,circle,inner sep=2pt] at (\x,\y){\phantom{0}};
\node[text=Teal,fill=PaleTeal,inner sep=2pt] at (\x,\z){$0$};
\fi}}
\draw[Blue,thick] (.64,1.84)--(1.08,.34);
\node[right,text=Ink] at (1.23,1.07){Exclude $x=y=1$};
\draw[Ink!30] (5.79,-.81)--(5.79,3.02);
\node at (8.48,2.63){Numbers of exclusions};
\foreach \y/\state/\n in {1.9/10/1,1.14/01/1,.38/00/17}{
\node at (7.26,\y) {values $\state$};
\node[text=Blue] at (9.83,\y) {$\n$};}
\end{tikzpicture}
\caption{Preserving the number of extensions. Each segment is
one ordered exclusion. Order the endpoints in the upper basis
first and those in the lower basis last. The remaining positions
are paired with fresh forced zeros. Each basis makes one choice,
so the three counts on the right are independent of the choices.}
\label{fig:balance}
\end{figure}

It remains to count extensions. For an ordered exclusion let
$w_{00},w_{10},w_{01}$ be the positive numbers of fillings of its
auxiliary vertices with the indicated endpoint values.
No equality of these numbers is assumed. Each suppressed position
costs the fixed factor $D w_{01}$ when the forced one comes second.
For every exclusion between ordinary positions $x$ and $y$ in bases
$F$ and $E$, use the two sets of additional exclusions in
Figure~\ref{fig:balance}.
\begin{itemize}
\item From each other position in $F$ to a fresh forced zero.
\item From a fresh forced zero to each other position in $E$.
\end{itemize}
Always use a different axis for the zero. The original exclusion
and these eighteen have exactly one pair $10$, one pair $01$ and
seventeen pairs $00$ in every solution. Their combined factor is
\[
                    D^{18}w_{10}w_{01}w_{00}^{17}.
\]
The auxiliary vertices of different exclusions are disjoint.
Multiply the two kinds of factors over the system to get
$M_\varphi$. All four constants can be counted once by finite
enumeration. For example, let $a,b,c$ be the numbers of fillings
for $00,10,01$ of the primitive exclusion. Sum over the choices
in the two bases, giving each completed pair factor eight when
both endpoints are zero and one when exactly one is selected.
Then the inserted basis of Lemma~\ref{lem:link} gives
\[
 w_{00}=a^9(b+9c),\qquad w_{10}=b^{10},\qquad w_{01}=9a^8 c^2 .
\]
Indeed the choice is its first column or one of the nine others.
For the input $10$ it must be the first, and for $01$ it must be
one of the others. The product has $O(s)$ bits. The construction keeps
bounded degree and linear size. Lemma~\ref{lem:list} proves
the remaining claims.
\end{proof}

\begin{corollary}\label{cor:hard}
Fix any prime $p$. Given a list of integer vectors of common
length a power of $p$ in dimension ten, existence of a basis
assignment is NP-complete. Counting the assignments is
$\#\mathrm P$-complete under polynomial-time metric reductions.
Both conclusions hold with polynomially bounded radius and
bounded degree, even when every perpendicular pair belongs to
a listed set of ten mutually perpendicular lines.

For an absolute $\epsilon>0$, it is NP-hard to distinguish
existence from the case where every binary labelling violates at
least a fraction $\epsilon$ of all bases of the given lines.
\end{corollary}
\begin{proof}
In fixed dimension enumerate the bases in polynomial time by
testing all ten-subsets. This gives membership in NP and the
corresponding counting class. Apply Theorem~\ref{main:logic}
to 3-SAT. For counting, divide the answer by $M_\varphi$.
Counting satisfying assignments of formulas with clauses of
size at most three is $\#\mathrm P$-complete. Indeed we can encode the circuit
of a polynomial-time witness verifier, using one variable per
wire and clauses imposing each binary gate's truth table.
For each witness its wire values are unique. The output is
required to be true.

For the last assertion use bounded-occurrence 3-SAT with a
constant gap at one \cite[Lemma 3.9]{JKK}. Take one basis per
variable without splitting occurrences, and remove unused
variables. Call a variable or clause defective if its own basis
or any basis in its suppressions fails. Call a comparison defective
if one of the bases of its exclusion fails. Decode each good
variable and give arbitrary values to the rest. Every false clause
is defective, meets a defective variable, or has a defective
comparison to one of its variables. Each failed basis accounts
for at most a bounded number of false clauses by bounded occurrence.
The total number of bases is linear in the clause count,
including the additional exclusions for counting. This proves the
gap. The constants are independent of $p$.
\end{proof}

In particular any Boolean relation on finitely many bits is the
projection of the set of basis assignments, with constant
multiplicity on the relation. Use a Boolean circuit for membership
and the unique wire extension in the proof. Taking convex hulls,
every $0/1$ polytope is a coordinate projection of the polytope
of mixtures of assignments on such a set of lines. The same graph
works at every prime. In dimensions at most nine the proper
colouring for odd denominators rules out even an empty relation
at any odd prime.

\section{Classical and quantum probabilities in dimension ten}\label{sec:classical}

For a finite system of lines let its \emph{classical polytope} be the
convex hull of its basis assignments. A point records the marginals
of a law on deterministic assignments satisfying every basis.
A density matrix $\rho$ instead gives $v^{\mathsf t}\rho v$ on
a line with real unit representative $v$. The next construction
makes the sum on the marked lines independent of $\rho$ even
though we can prescribe a Boolean relation on exactly those lines.

\begin{lemma}\label{lem:tight}
In Theorem~\ref{main:logic} let the marks be any $N$ of the variables,
with $40\mid N$ and $N\ge120$. We can require the marked unit
representatives $v_i$ to be pairwise nonorthogonal and to satisfy
\begin{equation}\label{eq:tight}
                \sum_{i=1}^N v_i v_i^{\mathsf t}=(N/10) I .
\end{equation}
The projections span the real symmetric matrices. Thus these
probabilities determine a real state, or the real part of a complex
state. This retains linear size, bounded degree, uniform multiplicity
over satisfying assignments of all variables, and the radius and
time bounds.
\end{lemma}
\begin{proof}
Every integer at least three is a sum of threes, fours and
fives. Accordingly use independent blocks of $10h$ images of a
unit vector $v$, for $h=12,16,20$. Take the ten cyclic shifts
of $v$, followed in each case by the $h$ sign changes given
by the rows of a matrix with ten orthogonal sign columns.
The sign sum kills the off-diagonal entries of the projections,
and the cyclic sum makes the diagonal constant. This proves
\eqref{eq:tight} block by block.

Here are the three small sign matrices, with indices starting at
zero. In order $12$ border an eleven by eleven array with a first
row and column of ones. Entry $a,b$ in the unbordered array is
$+1$ when $a-b$ is a nonzero square modulo eleven, and $-1$
otherwise. In order $16$ use $(-1)^{a\cdot b}$ on four-bit
strings in integer order. For $20$ rows take all cyclic shifts
of each of the two rows
\[
 \texttt{++++-+-+--}\qquad \texttt{--+++++-++}.
\]
Retain columns in the following order.
\[
\begin{array}{c|rrrrrrrrrr}
12&4&11&0&5&6&1&8&3&2&10\\
16&8&13&4&9&11&14&15&1&10&3\\
20&0&8&7&9&1&5&3&2&4&6
\end{array}
\]
We give the finite tests explicitly. The ten-column Gram matrix
is $hI$. For any two different rows their entrywise product
$z$ has $|\sum z_i|\le6$ and $z_i=z_{i+5}$ for some $0\le i<5$.
For the spanning test take $v=(1,2,\ldots,10)$ before normalization.
For each row $a$ and shift $s$ put $w_i=a_i(1+((i-s)\bmod 10))$.
Reduce the rows $(w_iw_j)_{i\le j}$ modulo $1009$ from left to
right, normalizing each new pivot to one and storing it for
later rows. The three ranks are $55,55,55$.
The short calculation is included in \texttt{anc/check\_frames.py}.
Consequently full span is a nonempty open polynomial condition
on the unit vector in each block.

Use independent unit vectors for the blocks near $e_1$ and, for odd
$p$, equal to it modulo four. We may take each to be $Ue_1$ for
a matrix $U$ near the identity and congruent to it modulo four
when required. To construct $U$ use ten reflections of norm one,
in five pairs, with each normal near $e_1$ and in its dyadic
class when required. Products over the real spheres cover
$\SO_{10}(\R)$ before imposing closeness. Thus we may avoid
finitely many proper polynomial conditions on the chosen
vector even inside this patch by the argument of
Lemma~\ref{lem:list}.

Indeed no relative signed permutation $g$ of two distinct
images in a block is scalar or skew-symmetric. Skew symmetry
would require a relative shift by five with opposite signs on
each transposition, the excluded row test. Thus each
inner product $v^{\mathsf t}g v$ is generically nonzero, and for
$g\ne\pm I$ the two lines are generically distinct.
For three images with distinct shifts, specialize $v=e_1$
to see independence. For the same shift on all three, the three
sign vectors are independent. Indeed a linear combination of two
nonproportional sign vectors taking only values $\pm1$ must be
one of them up to sign, by considering coordinates of agreement
and disagreement. This applies after removing the common nonzero
coordinate factors. When two shifts coincide, take the two
images to be $v$ and $Sv$ for a nonscalar sign change $S$.
Besides position one there are at least two positions of sign
opposite to its first sign. Pick such a $j$ distinct from the
image of position one under the third shift. At $v$ proportional
to $e_1+t e_j$ for small nonzero $t$, the first two images span
these two axes and the third escapes their plane. The same tests
with older blocks are proper since one new image can move freely and
the plane of two new images need not contain any given line.
For the latter assertion, if the relative shift is nonzero,
specialization to each axis gives coordinate pairs with empty
common intersection as subspaces apart from zero. For a pure
sign change vary the two components independently in its two
eigenspaces, each of dimension at least two.

Each marked line now lies near an axis $e_j$ and has an initial
completion near the identity by conjugating $U$ by the corresponding
signed permutation. For odd $p$ all these completions reduce to
the identity modulo four. Keep the mark and vary the other
columns independently in each completion by right multiplication
by rotations fixing $e_j$. Use ten norm-one reflections in the
other nine positions, again in nearly cancelling pairs with
prescribed dyadic residues. Before imposing closeness, each new column ranges on the sphere
perpendicular to the mark, and two new ones range over orthogonal
pairs there. This avoids extra perpendicularities, coincidences
and coplanar triples with the earlier lines. Indeed no earlier
line other than the mark is on the marked line, and a new column can
avoid the span of any two old lines. A new pair can avoid
containing any old line in its span. The placement has a fixed
number of stages with polynomially many conditions per stage,
as in Lemma~\ref{lem:list}. All initial changes can be kept
within the required $\delta/20$ tolerance.

Use each completed basis as a new copy of the corresponding
Boolean variable, with true position $j$ and any different false
position. Compare to the ordinary variable copy through a binary
basis using two indices outside both position pairs. Exclude unequal
values on both comparisons. Suppress unused positions and balance
the comparisons as before. Every added Boolean choice is unique.
The indices of the cyclic shifts, hence the resulting graph, can
be fixed independently of $p$. The enumeration argument also
works for these stages by choosing one new representative with its
matrix $U$ at a time, checking the sign, incidence and spanning tests, then completing one
basis at a time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:prob}]\phantomsection\label{proof:prob}
Use a circuit of size $O(N)$ checking that at most one input is
true. For example, store successive prefix disjunctions and forbid
a true input together with a true preceding prefix. The internal
variables are uniquely determined. Apply Lemma~\ref{lem:tight}
to the inputs. Every singleton pattern and the empty pattern
extend. Consequently
\[
                \sum_{i=1}^N x_i\le1
\]
is sharp on the classical polytope. For every density matrix the
left side is $N/10$ by taking the trace against \eqref{eq:tight}.
For optimality, the maximally mixed state gives $N/10$ on any
list of $N$ lines, and attainability of one marked event gives
classical maximum at least one. Even for nonnegative weights
summing to $N$, attainability of every marked event gives
classical maximum at least the largest weight, hence at least one.
\end{proof}

The inequality uses deterministic assignments respecting all
complete measurements, including the auxiliary bases. Pairwise
exclusivity on the marks alone gives no bound of this kind.
Some auxiliary outcomes are forced to zero. The statement about
individual attainability concerns every marked outcome.

\subsection*{Size of linear and semidefinite formulations}
Fix a finite system with at least one assignment. For each subset
$W$ of its marks consider the maximum $b(W)$ of
$\sum_{i\in W}x_i$ over its classical polytope.
A formulation at factor $\alpha\ge1$ uses one feasible region,
one prescribed point $z_x$ in the region for each assignment, and an
affine function $L_W$ for each $W$, such that
\[
 L_W(z_x)=\sum_{i\in W}x_i,\qquad
 L_W(z)\le\alpha b(W)\quad\text{throughout the region}.
\]
For linear formulations count inequalities, and for semidefinite
ones count matrix order, allowing affine equations. This is the
model of Pelleriti and Pokutta \cite[Appendix B]{PPform}.

\begin{theorem}\label{thm:extension}
For every fixed $\alpha\ge1$ there are colourable systems on
$n$ lines for arbitrarily large $n$, of bounded degree, requiring
$\exp(\Omega_\alpha(n))$ in both models. They have faithful
realizations of a common graph at every prime as in Theorem~\ref{main:logic},
with polynomial radius for each fixed prime, and their marks
may satisfy \eqref{eq:tight}. In particular the classical
polytopes can have exponential semidefinite extension complexity.
\end{theorem}
\begin{proof}
Use the bounded-degree graphs on $N$ vertices of Pelleriti and
Pokutta \cite[Theorem B.1]{PPform}, taking $N$ a sufficiently
large multiple of $2560$. Their stable-set optimization problem
for all zero-one weights on this one graph has formulation size
at least $\exp(c_\alpha N)$ in both models. Take one bit per vertex
and the clause $\neg x_i\vee\neg x_j$ for each edge.
The formula has linear size. Theorem~\ref{main:logic} and
Lemma~\ref{lem:tight} give $n=O_\alpha(N)$ and the stable sets
as exactly the possible marked choices. From any formulation
above, choose one extending assignment for each stable set, and
keep the same affine functions. This is a formulation of the
stable-set problem with the same factor. For $\alpha=1$ any
extension of the classical polytope gives such a formulation by
composing with its projection.
\end{proof}
The exponent is sharp in order since the simplex on the assignments
uses at most $2^n$ inequalities. A quantum objective
on these lines is given by a ten by ten matrix, and its maximum over density
matrices is the largest eigenvalue of the sum of the indicated
projections. The formulation bound above concerns the classical
maximum for the whole family of objectives.

\subsection*{One prescribed radius}
The exponent in Theorem~\ref{main:G} is absolute. The proof
uses increasing powers in solving the successive quadratic
equations. It leaves the following question at the sharp
dimension.
\begin{question}
Does $T_{10}(p)$ fail the basis rule for every odd prime $p$?
\end{question}
For $p=5$ the matrices \eqref{eq:ten} already have denominator
dividing five. An affirmative answer would work at every integer
radius with an odd prime divisor, by scaling the representatives.

\end{document}